\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,booktabs,tikz,fancyvrb}
\usetikzlibrary{arrows.meta}
\definecolor{accent}{RGB}{12,102,109}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={A uniform upper bound for acute sets},
  pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},
  pdfsubject={Acute sets in Euclidean space},
  pdfkeywords={acute sets, antipodal sets, translative packings, convex bodies}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[A uniform upper bound for acute sets]{A uniform upper bound for acute sets}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother
\date{}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Ball}{\mathbb B}
\newcommand{\one}{\mathbf 1}
\newcommand{\inter}{\operatorname{int}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\half}{\tfrac12}
\newcommand{\epszero}{\delta_*}

\begin{document}
\begin{abstract}
We prove that for every \(d\ge2\), an acute set in \(\R^d\) has fewer
than \(0.9995\cdot 2^d\) points. This improves the upper bound of
Gerencs\'er and Harangi by replacing the factor \(1-c/(d\log(d+1))\)
with a dimension-independent constant below one.
\end{abstract}
\maketitle

\section{Introduction}

A set \(S\subset\R^d\) is \emph{acute} if
\[
   \langle x-y,z-y\rangle>0
   \qquad\text{for all pairwise distinct }x,y,z\in S.
\]
Write \(A(d)\) for the largest possible cardinality of such a set.
If right angles are allowed, the vertices of a rectangular box give
\(2^d\) points. Danzer and Gr\"unbaum \cite{DG} proved that this is
optimal and characterized equality. For acute sets their theorem gives
\(A(d)\le 2^d-1\) when \(d\ge2\). In the other direction, Gerencs\'er
and Harangi \cite{GH19} constructed acute sets of size \(2^{d-1}+1\).
Their construction determines the exponential growth rate and leaves
a factor of two between the leading constants.

Gerencs\'er and Harangi \cite[Theorem~1.1]{GH26} obtained the bound
\[
    A(d)\le 2^d\left(1-\frac{c}{d\log(d+1)}\right)
\]
for an absolute \(c>0\). They asked whether \(A(d)/2^d\) is bounded
away from one uniformly in the dimension. Our main result answers
this question.

\begin{theorem}\label{thm:main}
For every integer \(d\ge2\),
\begin{equation}\label{eq:main}
                   A(d)<\frac{1999}{2000}\,2^d=0.9995\cdot 2^d.
\end{equation}
\end{theorem}

For \(2\le d\le10\), the classical bound \(A(d)\le 2^d-1\)
already implies \eqref{eq:main}, since \(2^d<2000\). The proof
below applies uniformly to all \(d\ge2\). Together with the
construction in \cite{GH19}, Theorem~\ref{thm:main} gives
\[
 \frac12\le \liminf_{d\to\infty}\frac{A(d)}{2^d}
 \le \limsup_{d\to\infty}\frac{A(d)}{2^d}\le \frac{1999}{2000}.
\]
The size of the gap is independent of how close the angles come to
\(\pi/2\). The theorem leaves open whether \(A(d)/2^d\) tends
to \(1/2\) and whether \(A(d)=2^{d-1}+1\) in every dimension.

\subsection{Outline of the argument}
The packing argument of Danzer and Gr\"unbaum associates to an
acute set a family of translates with disjoint interiors. Gerencs\'er and Harangi \cite{GH26}
compared two reflected packings to find many pairs with nearly
coincident midpoints. We combine bounds on the angular spread of
directed matchings in covariance coordinates with a count on both
sides of the cell boundary under a Gaussian translation of the packing.

First we prove that a matching whose edge vectors point almost in
the same direction cannot cover most of the set. We compare the
supporting functionals of two edges, using first and second moments
of one-dimensional projections. In each comparison a suitable choice
of weights makes the mean distance, or mean squared distance, between
the functionals cancel. Strict acuteness ensures that the cancelled
quantity is positive, even though it may be arbitrarily small.

Next we change coordinates so that the edge vectors in the matching
estimates serve as normals to the reference cell. Near a facet, a ball
tangent to the facet from the inside confines the possible normals to
a narrow cone. This observation is useful on both sides of the boundary.
We divide the displacements according to their excess over a supporting
plane and estimate one class at its exterior endpoint and the other at
its interior endpoint. The latter estimate uses the \emph{same} Gaussian
vector for all displacements at an interior point. This produces a
matching after the arrows are reversed. Comparing the two counts gives
a contradiction through a finite rational inequality.

\section{The packing and its one-dimensional projections}\label{sec:packing}

We write \(|H|\) for volume in the relevant affine space and \(\#S\)
for cardinality. In each coordinate system, \(u\cdot v\) denotes the
standard Euclidean inner product and \(\norm{u}\) its associated norm.
Write
\(h_H(v)=\max_{x\in H}v\cdot x\) for the support function of a compact
convex set. Sums and differences of sets are in the Minkowski sense.

\subsection{Normalization}
It suffices to bound finite acute sets, since the condition passes to
subsets. Assume that \(S\) has at least two points and put
\[
           K=\conv S,\qquad D=\frac{K-K}{2},\qquad B=\frac{K+D}{2}.
\]
Before any change of coordinates, the functional \(x\mapsto(q-p)\cdot x\)
on \(K\) attains its minimum uniquely at \(p\) and its maximum uniquely
at \(q\), for distinct \(p,q\in S\). Indeed the two strict inequalities
at every other vertex are precisely the angle conditions at \(p\) and
\(q\). Thus \(q-p\in\partial(K-K)\), with boundary relative to the
linear span of \(K-K\).

As in the packing principle of \cite[Lemma~3.1]{GH26}, the sets \(p+D\)
have disjoint relative interiors, since \(D-D=K-K\).
The cells \((p+D)/2\) lie in \(B\). Moreover,
\begin{equation}\label{eq:pack}
                   B-B=2D,\qquad |B|\le |D|,
\end{equation}
where the volume inequality follows by applying Brunn--Minkowski to
\(B\) and \(-B\). Comparing volumes in dimension \(k=\dim K\) gives
\(\#S\le 2^k\). If \(k<d\) this proves \eqref{eq:main}. Henceforth
\(K\) is full-dimensional.

Make an invertible linear change of coordinates so that a uniform
random point \(U\) in \(D\) satisfies \(\Cov U=I\). We keep the same
letters for the transformed sets. Central symmetry gives \(\E U=0\).
The original inner product in these coordinates has a symmetric
positive definite matrix \(M\). For distinct \(p,q\in S\) set
\begin{equation}\label{eq:dual}
  w=q-p,\qquad b_w=\frac{Mw}{w^\mathsf{T}Mw},\qquad
  b_w\cdot w=1,\qquad h_D(b_w)=\half .
\end{equation}
The extrema of \(b_w\) on \(K\) are still attained uniquely at
\(p\) and \(q\). Until Section~\ref{sec:normals}, we work in these
covariance coordinates. Set
\[
           N=\#S,\qquad \rho=2^{-d}N,\qquad \delta=1-\rho .
\]

\subsection{Spread of a subset}
We shall use the following piecewise linear function on \([0,1]\).
\begin{equation}\label{eq:L}
 L(f)=\max\left\{f-\frac12,\ \frac65 f-\frac{611}{1000},\
                                \frac75 f-\frac{373}{500}\right\}.
\end{equation}

\begin{lemma}\label{lem:spread}
Let \(H\subset S\), \(f=2^{-d}\#H\). For every unit vector \(a\)
and every \(c\in\R\),
\begin{equation}\label{eq:spread}
        \sqrt{2}\,2^{-d}\sum_{p\in H}|a\cdot p-c|\ \ge\ L(f).
\end{equation}
\end{lemma}

\begin{proof}
The density \(g(x)\) of \(a\cdot U\) is the \((d-1)\)-dimensional
volume of the section \(D\cap\{z:a\cdot z=x\}\) divided by \(|D|\).
It is even by symmetry, log-concave by Brunn--Minkowski, and of
variance one by our normalization. We first prove that
\begin{equation}\label{eq:marginal}
           g(x)\ge g(0)\exp(-\sqrt 2\,x)\qquad(0\le x\le1).
\end{equation}
The support of \(g\) is a symmetric interval by evenness and
log-concavity. If it were contained in \([-1,1]\), absolute continuity
would give \(|a\cdot U|<1\) almost surely, contradicting the second
moment. Thus \([-1,1]\) lies in the interior of the support, where
\(g\) is positive. If \eqref{eq:marginal} fails at \(u\in(0,1]\), set
\(\alpha=u^{-1}\log(g(0)/g(u))>\sqrt2\). By log-concavity the ratio
\(g(x)e^{\alpha x}/g(0)\) is at least one on \([0,u]\), equals one at
\(u\), and is nonincreasing on \([u,\infty)\). Write \(\gamma\) for
its value at \(1\). Comparing on the two sides of the sign change of
\(x^2-1\) gives
\begin{align*}
 0&=\int_0^\infty (x^2-1)\frac{g(x)}{g(0)}\dd x\\
  &\le \int_0^u(x^2-1)e^{-\alpha x}\dd x
           +\gamma\int_u^\infty(x^2-1)e^{-\alpha x}\dd x .
\end{align*}
The last expression is affine in \(\gamma\in[0,1]\). It is strictly
negative at zero, and at one it is \(2/\alpha^3-1/\alpha<0\).
This contradiction proves \eqref{eq:marginal}.

The half difference of any section of \(B\) perpendicular to \(a\)
lies in the central section of \(D\), by \eqref{eq:pack}. Applying
Brunn--Minkowski in the section hyperplane bounds the
\((d-1)\)-dimensional volume of the section of \(B\) by \(|D|g(0)\).
At height \(v/2\) the corresponding section of the cell \((p+D)/2\)
has \((d-1)\)-dimensional volume \(2^{1-d}|D|g(v-a\cdot p)\).
Consequently, for almost every \(v\),
\[
               2^{-d}\sum_{p\in H}g(v-a\cdot p)\le \frac{g(0)}2.
\]
For \(z\in\{0,1/5,2/5\}\) the tangent line to the exponential in
\eqref{eq:marginal} gives
\[
             \frac{g(x)}{g(0)}\ge e^{-z}(1+z-\sqrt2\,|x|)
                         \qquad(x\in\R).
\]
Indeed \(1+z\le7/5<\sqrt2\), so the right side is negative outside
\([-1,1]\). Substitute this continuous lower bound and let \(v\to c\)
through valid heights. The left side of \eqref{eq:spread} is at least
\((1+z)f-e^z/2\). The three choices of \(z\) prove the claim, using
\(e^{1/5}<1.222\) and \(e^{2/5}<1.492\). For both estimates one can
sum through degree four and bound the remainder by
\(z^5/[120(1-z/6)]\).
\end{proof}

\subsection{Projected length of a matching}
A \emph{directed matching} is a collection \(p_i\to q_i\), \(1\le i\le m\),
of ordered pairs in \(S\) with all \(2m\) endpoints distinct. We write
\(w_i=q_i-p_i\) and \(f=2m/2^d\). Thus \(f\) is the number of endpoints
divided by \(2^d\), and \(0\le f\le\rho\).

\begin{lemma}\label{lem:length}
For any directed matching and any unit vector \(n\),
\begin{equation}\label{eq:length}
              2^{-d}\sum_{i=1}^m n\cdot w_i
                   \le (2-\rho+f)\frac{\sqrt3}{2}.
\end{equation}
\end{lemma}

\begin{proof}
Let \(Y=n\cdot U\). Its density is even and nonincreasing on the
positive half-line. Its superlevel sets are therefore intervals
centered at zero. Write \(r(v)\) for the half-length at level \(v\),
taking \(r(v)=0\) for an empty interval. Integrating the indicators
of these intervals gives the density, so \(\int_0^\infty 2r(v)\dd v=1\).
Choose a random level \(V\) with density \(2r(v)\) on \((0,\infty)\)
and put \(\Lambda=r(V)\).
A uniform draw from \([-\Lambda,\Lambda]\) then has the law of \(Y\).
Taking the first absolute and second moments gives
\begin{equation}\label{eq:abs}
 \E|Y|=\frac{\E\Lambda}{2}\le\frac{\sqrt{\E\Lambda^2}}2
       =\frac{\sqrt{3\E Y^2}}{2}=\frac{\sqrt3}{2}.
\end{equation}

Take two measurable subsets \(B_+,B_-\) of \(B\), each of volume
\(\rho|D|/2\). We claim that
\begin{equation}\label{eq:tails}
 \frac{1}{|D|}\left(\int_{B_+}n\cdot x\dd x-\int_{B_-}n\cdot x\dd x\right)
       \le \E|Y|.
\end{equation}
For \(0<u<\rho/2\), let \(h_+(u)\) and \(h_-(u)\) be the upper and
lower quantiles of \(n\cdot x\) for the measure \(\dd x/|D|\)
restricted to \(B_+\) and \(B_-\), respectively. Thus the part of
\(B_+\) above \(h_+(u)\) and the part of \(B_-\) below \(h_-(u)\)
each have volume \(u|D|\), since hyperplanes have zero volume.
By Brunn--Minkowski the half difference of these parts has volume
at least \(u|D|\). It lies in \(D\) at height at least
\((h_+(u)-h_-(u))/2\). If \(Q_Y(u)\) is the upper quantile given by
\(\Prob(Y\ge Q_Y(u))=u\), we obtain
\[
                   h_+(u)-h_-(u)\le 2Q_Y(u).
\]
The left side of \eqref{eq:tails} is the integral of this difference
over \(0<u<\rho/2\), by the quantile representation of the two height
distributions. Since \(\rho/2\le1/2\) and \(Y\) is symmetric,
\(Q_Y(u)\ge0\) throughout \(0<u\le1/2\). The integral is therefore
at most \(2\int_0^{1/2}Q_Y(u)\dd u=\E|Y|\).

Place the entire target cells in \(B_+\) and the entire source cells
in \(B_-\). Split each unmatched cell \((p+D)/2\) by the sign of
\(n\cdot(2x-p)\), assigning its two halves to \(B_+\) and \(B_-\)
accordingly. Both sets have the required volume. The left side of
\eqref{eq:tails} becomes
\[
          \frac12\,2^{-d}\sum_i n\cdot w_i+\frac{\rho-f}{2}\E|Y|.
\]
The claim follows from \eqref{eq:tails} and \eqref{eq:abs}.
\end{proof}

\subsection{Second moments}
Let \(Z\) have the symmetric Laplace distribution of variance one,
so \(\Prob(|Z|>x)=e^{-\sqrt2 x}\) for \(x\ge0\). Denote by \(C_2(f)\)
the integral of \(Z^2\) over the central interval of probability \(f\).
Thus, with the endpoint at \(f=1\) interpreted by integration,
\begin{equation}\label{eq:L2}
 C_2(f)=\frac12\int_0^f \log^2(1-u)\dd u,
 \qquad L_2(f)=4C_2(f)-f .
\end{equation}

\begin{lemma}\label{lem:second}
For any \(H\subset S\) of normalized cardinality \(f=2^{-d}\#H\), unit
vector \(e\) and \(c\in\R\),
\begin{equation}\label{eq:spread2}
             2^{-d}\sum_{p\in H}(e\cdot p-c)^2\ge L_2(f).
\end{equation}
If \(P\) is uniform on \(S\), then
\begin{equation}\label{eq:upper2}
                  \rho\operatorname{Var}(e\cdot P)\le 4/\rho-\rho.
\end{equation}
\end{lemma}

\begin{proof}
For the first assertion let \(V_H\) be the union of the cells
\((p+D)/2\) with \(p\in H\), so \(|V_H|=f|D|\). For \(a\ge0\),
taking the half difference of the portion of \(V_H\) in the slab
\(|e\cdot x-c/2|\le a\) and applying Brunn--Minkowski gives
\[
 \frac{|\{x\in V_H:|e\cdot x-c/2|\le a\}|}{|D|}
        \le \Prob(|e\cdot U|\le a).
\]
Write \(k(u)\) for the increasing quantile of \(|e\cdot U|\).
Integrating the complementary tails against \(2a\dd a\), with the
lower bound \((f-\Prob(|e\cdot U|\le a))_+\), gives
\begin{equation}\label{eq:central}
 \frac14\left(2^{-d}\sum_{p\in H}(e\cdot p-c)^2+f\right)
 =\frac1{|D|}\int_{V_H}(e\cdot x-c/2)^2\dd x
 \ge\int_0^f k(u)^2\dd u .
\end{equation}

For \(a\ge0\), the survival probability \(S_e(a)=\Prob(|e\cdot U|>a)\)
is twice the normalized volume of the cap \(e\cdot x\ge a\) in \(D\).
It is positive on \([0,h_D(e))\) and vanishes beyond this interval.
Interpolation of caps and Brunn--Minkowski give concavity of
\(\log S_e\) on \([0,h_D(e))\). There \(-\log S_e\) is convex and
strictly increasing from zero, since every slab of positive width
inside the support has positive volume. Its inverse is concave and
vanishes at zero, so the ratio of the inverse to its argument is
nonincreasing. At the argument \(-\log(1-u)\), this ratio is
\(k(u)/[-\log(1-u)]\) for \(0<u<1\). In particular \(k(u)^2\) crosses
\(\log^2(1-u)/2\) at most once, from above to below, allowing an
interval of equality. The integrals over \((0,1)\) both equal one.
Hence the integral on the right of \eqref{eq:central} is at least
\(C_2(f)\), proving \eqref{eq:spread2}.

For the upper bound let \(V=V_S\). In \(V\times V\) consider the two
sets given by \(e\cdot(x-y)\ge a\) and \(e\cdot(x-y)\le-a\), respectively.
They have equal volume. Their half difference lies in \(D\times D\)
and satisfies the first inequality. Brunn--Minkowski in dimension
\(2d\) thus bounds the volume of the first set by the corresponding
volume in \(D\times D\). If \(X,X'\) are independent and uniform on
\(V\), and \(U,U'\) are independent and uniform on \(D\), we have
\[
       \rho^2\Prob(|e\cdot(X-X')|\ge a)
                     \le\Prob(|e\cdot(U-U')|\ge a).
\]
Integrating gives \(\rho^2\operatorname{Var}(e\cdot X)\le1\).
The cells \((p+D)/2\), \(p\in S\), have equal volume and disjoint
interiors. Thus \(X\) has the law of \((P+U)/2\) with \(P,U\)
independent. Substituting
\(4\operatorname{Var}(e\cdot X)=\operatorname{Var}(e\cdot P)+1\)
gives \eqref{eq:upper2}.
\end{proof}

\section{Angular spread of a directed matching}\label{sec:matching}

Let the displacement vectors \(w_i=q_i-p_i\) of a directed matching
make angles at most \(\theta<\pi/2\) with a unit vector \(n\).
We prove two bounds, the first effective as soon as \(f>1/2\) and the
second particularly useful for \(f\) close to one.

\begin{proposition}\label{prop:cone}
If the endpoint mass \(f=2m/2^d\) exceeds \(1/2\), then
\begin{equation}\label{eq:slope1}
                 L(f)\le \sqrt6\,(2-\rho+f)\tan\theta .
\end{equation}
If also \(\theta\le\pi/4\), then
\begin{equation}\label{eq:slope2}
                 L_2(f)\le 8(4/\rho-\rho)\sin^2\theta .
\end{equation}
\end{proposition}

\begin{proof}
Let \(b_i=b_{w_i}\) as in \eqref{eq:dual}. For two indices put
\[
  D_{ij}=\norm{b_i-b_j},\qquad
  g_{ik}=1-b_i\cdot w_k
        = b_i\cdot(p_k-p_i)+b_i\cdot(q_i-q_k).
\]
Both terms in the last sum are nonnegative. Also \(D_{ij}>0\) when
\(i\ne j\), since a common functional would have two distinct
minimizers. As \(d\ge2\) and \(f>1/2\), there are at least two edges.

For \(i\ne j\), apply Lemmas~\ref{lem:spread} and~\ref{lem:second}
to all endpoints, with
\[
          e=\frac{b_i-b_j}{D_{ij}},\qquad
          c=\frac{b_i\cdot p_i-b_j\cdot p_j}{D_{ij}} .
\]
For edge \(k\) the two deviations, multiplied by \(D_{ij}\), are
\[
           u=D_{ij}(e\cdot p_k-c),\qquad
           D_{ij}(e\cdot q_k-c)=u-g_{ik}+g_{jk}.
\]
We have \(-g_{jk}\le u\le g_{ik}\). For each of the functions
\(|\cdot|\) and \(|\cdot|^2\), the sum of its values on these deviations
is convex in \(u\) and attains its maximum at an endpoint of the interval.
We obtain the two estimates
\begin{align}
  L(f)D_{ij}&\le \sqrt2\,2^{-d}\sum_k(g_{ik}+g_{jk}),\label{eq:gaps1}\\
  L_2(f)D_{ij}^2&\le 2^{-d}\sum_k(g_{ik}^2+g_{jk}^2).\label{eq:gaps2}
\end{align}
They hold trivially also for \(i=j\).

\smallskip
\noindent\emph{First moments.}
Write \(w_i=\ell_i(n+v_i)\), where \(\ell_i=n\cdot w_i>0\),
\(v_i\perp n\), and \(\norm{v_i}\le\tan\theta\).
Set \(W_1=\sum_i\ell_i\) and draw \(I,J\) independently with
probabilities \(\ell_i/W_1\). Using \(b_k\cdot w_k=1\) and
interchanging \(I,J\) gives
\begin{align*}
  \sum_k\E g_{Ik}
     &=W_1\E[(b_J-b_I)\cdot(n+v_J)]\\
     &=\frac{W_1}{2}\E[(b_J-b_I)\cdot(v_J-v_I)]
       \le W_1\tan\theta\,\E D_{IJ}.
\end{align*}
Since \(m\ge2\) and every \(\ell_i>0\), we have \(\Prob(I\ne J)>0\).
On this event \(D_{IJ}>0\). We may therefore average \eqref{eq:gaps1}
and cancel \(\E D_{IJ}\), obtaining
\(L(f)\le 2\sqrt2\,2^{-d}W_1\tan\theta\).
The projected length estimate \eqref{eq:length} yields \eqref{eq:slope1}.

\smallskip
\noindent\emph{Second moments.}
Put \(r_i=\norm{w_i}\), \(\omega_i=w_i/r_i\) and assume
\(\theta\le\pi/4\). We claim that
\begin{equation}\label{eq:opposite}
              \frac{g_{ik}^2}{r_k^2}+\frac{g_{ki}^2}{r_i^2}
                      \le D_{ik}^2\sin^2(2\theta).
\end{equation}
Indeed the scalar products of \(b_i-b_k\) with \(\omega_i,\omega_k\)
are \(a=g_{ki}/r_i\) and \(-b=-g_{ik}/r_k\), respectively, where
\(a,b\ge0\). If \(z=\omega_i\cdot\omega_k<1\), the squared norm of its
projection onto their span is
\[
                 \frac{a^2+b^2+2zab}{1-z^2}\le D_{ik}^2 .
\]
Since \(z\ge\cos(2\theta)\ge0\), this proves \eqref{eq:opposite}.
For \(z=1\) both scalar products are zero.

Now put \(W_2=\sum_i r_i^2\), and draw \(I,J\) independently with
probabilities \(r_i^2/W_2\). Symmetrizing in \(i,k\), we find
\begin{align*}
 2\sum_k \E g_{Ik}^2
    &=\frac1{W_2}\sum_{i,k}r_i^2 r_k^2
                  \left(\frac{g_{ik}^2}{r_k^2}+\frac{g_{ki}^2}{r_i^2}\right)\\
    &\le W_2\sin^2(2\theta)\,\E D_{IJ}^2 .
\end{align*}
Again \(m\ge2\), the weights \(r_i^2/W_2\) are positive and
\(D_{ij}>0\) for \(i\ne j\), so \(\E D_{IJ}^2>0\).
Averaging \eqref{eq:gaps2} and cancelling this expectation gives
\(L_2(f)\le 2^{-d} W_2\sin^2(2\theta)\). Center the endpoint
projections at the mean of \(n\cdot P\). Since the endpoints are
distinct, the inequality \((x-y)^2\le 2x^2+2y^2\) gives
\[
    W_2\cos^2\theta\le \sum_i(n\cdot w_i)^2
                  \le 2N\operatorname{Var}(n\cdot P).
\]
Apply \eqref{eq:upper2} and \(\sin(2\theta)=2\sin\theta\cos\theta\)
to conclude.
\end{proof}

\subsection{A threshold for the aperture}
For the rest of the proof assume, towards a contradiction, that
\begin{equation}\label{eq:assume}
             \delta\le\epszero=\frac1{2000},
                  \qquad \rho\ge\frac{1999}{2000}.
\end{equation}
For \(1/2\le f\le1\), define
\begin{equation}\label{eq:beta}
 \begin{split}
 z(f)&=\frac{L(f)^2}{6(1+f+\epszero)^2},\qquad
 v(f)=\frac{(L_2(f))_+}{24.03},\\
 \beta(f)&=\max\left\{\frac{2z(f)}{4+z(f)},\
                              \frac{v(f)}2+\frac{3v(f)^2}{8}\right\}.
 \end{split}
\end{equation}
Here \(x_+=\max(x,0)\). All terminating decimals denote exact rationals.
The function \(\beta\) is nondecreasing on \([1/2,1]\). Indeed each affine term of
\(L(f)\) in \eqref{eq:L} divided by \(1+f+\epszero\) is increasing, while \(L_2\)
is convex with \(L_2(0)=0\), so its positive part is nondecreasing.

For a matching as in Proposition~\ref{prop:cone} with \(f>1/2\) we have
\begin{equation}\label{eq:threshold}
                          \sec\theta-1\ge\beta(f).
\end{equation}
In fact \eqref{eq:slope1} gives \(\tan^2\theta\ge z(f)\) and
\(\sqrt{1+z}-1\ge2z/(4+z)\) for \(z\ge0\). For \(\theta\le\pi/4\),
\eqref{eq:slope2} and \(8(4/\rho-\rho)<24.03\) give
\(\sin^2\theta\ge v(f)\). Use
\((1-v)^{-1/2}\ge1+v/2+3v^2/8\) for \(0\le v<1\).
For \(\theta>\pi/4\) the second term in \eqref{eq:beta} is smaller
than \(\sqrt2-1\), since \(L_2(f)\le L_2(1)=3\) by convexity.

\section{Supporting normals and distances to the boundary}\label{sec:normals}

\subsection{A second change of coordinates}
We now use \(T=\lambda M\), with \(\lambda>0\) chosen so that the
surface area of \(C=TD\) equals \(|C|\). This is possible by homogeneity.
Put \(E=TB\). Since \(S\) is finite and \(K\) is full-dimensional,
\(C=T((K-K)/2)\) is a full-dimensional centrally symmetric convex
polytope. We have \(C=-C\), \((E-E)/2=C\), and the translates
\(Tp+C\), \(p\in S\), have disjoint interiors in \(2E\).
Write \(\dd\mu(x)=\dd x/|C|\). A vector \(w=q-p\) in the covariance
coordinates satisfies
\begin{equation}\label{eq:normal}
                  w\cdot Tw=2h_C(w).
\end{equation}
Indeed \(h_C(w)=\lambda h_D(Mw)\) by symmetry of \(M\), so this
follows from \eqref{eq:dual}. Thus the vector \(w\) whose direction
we controlled in Section~\ref{sec:matching} is a supporting normal
to \(C\) at \(Tw/2\). The displacement of the translates is \(Tw\).

\begin{lemma}\label{lem:arrows}
At \(x\notin C\) draw an arrow \(p\to q\) whenever
\begin{equation}\label{eq:arrow}
                   x'=x-T(q-p)\in\inter C.
\end{equation}
These arrows form a directed matching. For each arrow, set
\(\omega=(q-p)/\norm{q-p}\), \(s=\operatorname{dist}(x,C)\) and
\(u=\operatorname{dist}(x',\partial C)\). The number
\begin{equation}\label{eq:height}
       \ell=\omega\cdot x-h_C(\omega)
            =h_C(-\omega)+\omega\cdot x'
       \qquad\text{satisfies}\qquad u\le\ell\le s .
\end{equation}
\end{lemma}

\begin{proof}
A loop is impossible. Two arrows sharing their source or sharing
their target would put \(T(q-p)\) in \(\inter(2C)\) for some
distinct vertices \(p,q\), contrary to \eqref{eq:normal}.
For consecutive arrows \(p\to q\to z\), put \(w=q-p\) and \(v=z-q\).
The functional \(Mw\) is maximized at \(q\), so \(w\cdot Tv\le0\).
It follows that \(w\cdot T(w-v)\ge2h_C(w)\). Yet \(T(w-v)\) is the
difference of two interior points of \(C\), which is impossible.
This argument also excludes a two-cycle.

The identity in \eqref{eq:height} follows from \eqref{eq:normal}
and symmetry of \(C\). The ball of radius \(u\) about \(x'\) is in
\(C\), so \(h_C(-\omega)\ge -\omega\cdot x'+u\). Evaluating
\(h_C(\omega)\) at the nearest point of \(C\) to \(x\) gives
\(\ell\le s\).
\end{proof}

\subsection{Tangent balls}
Let \(\Ball\) be the closed Euclidean unit ball. Choose \(y\) on
\(\partial C\) according to the probability measure \(\dd A(y)/|C|\),
where \(A\) is surface area. Almost surely \(y\) lies in the relative
interior of a facet. With \(n=n(y)\) its outer unit normal, put
\[
 R=R(y)=\max\{r\ge0:y-rn+r\Ball\subset C\}.
\]
The law of \(R\) controls how much volume is available at prescribed
distances from the boundary.

\begin{lemma}\label{lem:radius}
For \(v\ge0\),
\begin{equation}\label{eq:radius}
   \E R=1,\qquad \E\min(R,v)\ge 1-e^{-v},\qquad
                         \Prob(R\ge v)\ge 1-v.
\end{equation}
Under \(\mu\), the interior distance \(u\) to \(\partial C\) has
density \(\Prob(R\ge u)\) almost everywhere. On the exterior, the
distance \(s\) to \(C\) has density at most \(e^s\).
\end{lemma}

\begin{proof}
The distance from an interior point to the boundary is the minimum
of the slacks in the facet inequalities with unit normals. A tie
between distinct inequalities occurs on a null set. When the minimum
is unique, the point has the form \(y-un\) for a point \(y\) in the
relative interior of the nearest facet. Conversely that facet remains
nearest along \(y-un\) exactly as long as \(y-un+u\Ball\subset C\).
These balls are nested, so the allowed interval is \(0\le u\le R(y)\).
In particular the volume element in these coordinates is
\(\dd A(y)\dd u\). This proves the interior density formula and gives
\begin{equation}\label{eq:erosion}
 F(v)=\frac{|\{z:z+v\Ball\subset C\}|}{|C|}=\E(R-v)_+ .
\end{equation}
Hence \(\E R=1\), and \(F'(0+)=-1\) since \(R>0\) almost surely.

The bodies in \eqref{eq:erosion} contain the corresponding Minkowski
interpolations at intermediate parameters. Brunn--Minkowski implies
that \(F\) is log-concave on its positive interval. Thus \(F(v)\le e^{-v}\)
and \(\E\min(R,v)=1-F(v)\ge1-e^{-v}\). For \(v>0\) with \(F(v)>0\),
the left derivative of \(\log F\) is at most \(-1\), whence
\[
                  \Prob(R\ge v)=-F'(v-)\ge F(v)\ge1-v .
\]
The last inequality follows from \eqref{eq:erosion} and holds also
where \(F\) vanishes.

For the exterior put \(V(s)=|C+s\Ball|/|C|\). The first two terms of
Steiner's formula for the outer parallel body
\cite[\S\,15.2, p.~407]{HRZ} give
\[
   |C+s\Ball|=|C|+sA(\partial C)+O_C(s^2)\qquad(s\downarrow0).
\]
Indeed the prisms over the relative interiors of the facets contribute
\(sA(\partial C)\), since the nearest point in \(C\) is unique.
The rest of the outer layer lies within distance \(s\) of finitely
many faces of codimension at least two. Each such neighborhood has
volume \(O_C(s^2)\). Since \(A(\partial C)=|C|\), it follows that
\(V(0)=V'(0+)=1\). By Steiner's formula \(V\) is a polynomial,
and by Brunn--Minkowski \(\log V\) is concave. Thus
\((\log V)'(s)\le1\), so \(V'(s)\le V(s)\le e^s\).
The exterior distance density is \(V'(s)\).
\end{proof}

\section{Gaussian translation of the packing}\label{sec:translation}

Let \(G\) be standard Gaussian in \(\R^d\) and \(t>0\). Define
\[
   p_t(x)=\Prob(x+tG\in C),\qquad
   H(t)=\int_{C^c}p_t\dd\mu=\int_C(1-p_t)\dd\mu .
\]
The equality follows by translation invariance. Write \(m(x)\) for
the number of arrows in Lemma~\ref{lem:arrows} and set
\[
        f(x)=2^{1-d}m(x),\qquad J(t)=\int_{C^c} f(x)p_t(x)\dd\mu(x).
\]
We have \(0\le f(x)\le\rho\). We first bound the difference
\(\rho H(t)-J(t)\) from above by counting the volume missed by the
packing after translation.

\begin{proposition}\label{prop:upper}
For all \(t>0\),
\begin{equation}\label{eq:heat-upper}
                \rho H(t)-J(t)\le 2\delta(1+t/5)+t^2/16.
\end{equation}
\end{proposition}

\begin{proof}
For a fixed vector \(v\) and \(a\ge0\) put
\[
     H_v(a)=\frac{|C\setminus(C+av)|}{|C|},\qquad
     \sigma(v)=\frac{1}{2|C|}\int_{\partial C}|v\cdot n(y)|\dd A(y).
\]
Then \(H_v(a)\le a\sigma(v)\). For \(v\ne0\), the length lost
on each line parallel to \(v\) is the minimum of the chord length
and \(a\norm v\). The projection area perpendicular to \(v\), times
\(\norm v\), is \(|C|\sigma(v)\), by projecting the two sets of
facets facing \(v\) and \(-v\) separately. The case \(v=0\) is immediate.

Interpolation of the intersections \(C\cap(C+av)\) and
Brunn--Minkowski give \((1-H_v(t/2))^2\ge1-H_v(t)\). Consequently
\[
     H_v(t/2)-\tfrac12 H_v(t)\le\tfrac12 H_v(t/2)^2
                                      \le t^2\sigma(v)^2/8 .
\]
For each unit normal \(n\), \(G\cdot n\) is standard normal.
The surface area normalization and Cauchy--Schwarz on the boundary
therefore give
\[
        \E\sigma(G)=\frac1{\sqrt{2\pi}}<\frac25,\qquad
        \E[\sigma(G)^2]\le\frac14,
\]
where the strict inequality uses \(2\pi>25/4\). Taking expectations
and using \(\E H_G(t)=H(t)\) yields
\begin{equation}\label{eq:heat-scale}
        H(t/2)-\tfrac12 H(t)\le t^2/32,\qquad H(t)\le 2t/5.
\end{equation}

We next compare the absolute losses of \(E\) and \(C\). For a unit
vector \(e\) and \(r\ge0\), let \(A_E(r)\subset e^\perp\) be the bases
of nonempty chords of \(E\) parallel to \(e\) of length at least \(r\).
Define \(A_C(r)\) likewise. Half the difference of two such chords
of \(E\) is a segment of length at least \(r\) in \(C=(E-E)/2\). Thus
\[
             (A_E(r)-A_E(r))/2\subset A_C(r),
             \qquad |A_E(r)|\le |A_C(r)|
\]
by Brunn--Minkowski in \(e^\perp\). On a line parallel to \(e\)
with chord length \(L\), translation by \(ae\) loses length
\(\min(L,a)=\int_0^a\one_{\{L\ge r\}}\dd r\). Integrating over
\(e^\perp\) and applying Fubini to the two bodies gives
\begin{equation}\label{eq:chords}
 \begin{aligned}
 |E\setminus(E+ae)|
     &=\int_0^a |A_E(r)|\dd r
       \le \int_0^a |A_C(r)|\dd r
       = |C\setminus(C+ae)|.
 \end{aligned}
\end{equation}

Finally put \(\mathcal V=\bigcup_{p\in S}(Tp+C)\). We claim that
\begin{equation}\label{eq:packing-loss}
  \rho H(t)-\tfrac12 J(t)
  =\frac1{2^d|C|}\int_{\mathcal V^c}\Prob(z+tG\in\mathcal V)\dd z
  \le \delta+H(t/2).
\end{equation}
For the identity, sum the probabilities of entering \(Tp+C\) and set
\(z=Tp+x\) in the term indexed by \(p\). For \(x\notin C\), the
condition \(Tp+x\notin\mathcal V\) fails precisely when \(p\) is a
source of an arrow at \(x\), up to the finite union of translated
boundaries. The number of surviving terms is \(N-m(x)\), since
sources are distinct. Each has probability \(p_t(x)\).

For the inequality, the part in \(2E\setminus\mathcal V\) contributes
at most
\[
    \frac{|2E|-|\mathcal V|}{2^d|C|}
        =\frac{|E|}{|C|}-\rho
        =\frac{|B|}{|D|}-\rho\le1-\rho=\delta,
\]
where \(T\) preserves volume ratios and we used \eqref{eq:pack}.
On \((2E)^c\), replace
\(\mathcal V\) by \(2E\) in the probability. For each shift the resulting
integral is the volume of \(2E\) lost under translation. Scaling by two
and applying \eqref{eq:chords} bounds the normalized expectation by
\(H(t/2)\). This proves \eqref{eq:packing-loss}. Subtracting
\(\rho H(t)/2\) and using \eqref{eq:heat-scale} now gives
\[
 \tfrac12(\rho H(t)-J(t))
 \le\delta+H(t/2)-\tfrac12 H(t)+\tfrac{\delta}{2}H(t)
 \le\delta(1+t/5)+t^2/32.\qedhere
\]
\end{proof}

\section{Counting displacements at both endpoints}\label{sec:twosides}

Let \(\phi\) and \(Q\) be the density and upper tail of a standard
one-dimensional Gaussian. Fix \(t,h>0\). For \(b\ge0\) put
\begin{align}
 I_{\rm out}(b)&=\E\int_0^{bR} Q((h+\eta)/t)\dd\eta,\label{eq:Iout}\\
 I_{\rm in}(b)&=\E\int_0^{\min\{h,b(R-h)_+\}}Q((h-\eta)/t)\dd\eta,\label{eq:Iin}\\
 \mathcal D(t,h)&=\int_h^\infty Q(s/t)(e^s-1+s)\dd s.\label{eq:penalty}
\end{align}
The expectations refer to the surface law of Lemma~\ref{lem:radius}.
Each of the first two terms measures a reduction in the number of
possible endpoints near the distance level \(h\).

\begin{proposition}\label{prop:lower}
Under assumption \eqref{eq:assume},
\begin{equation}\label{eq:heat-lower}
 \rho H(t)-J(t)\ge
 \int_{1/2}^\rho\bigl(I_{\rm out}(\beta(f))+I_{\rm in}(\beta(f))\bigr)
                 \dd f-\mathcal D(t,h).
\end{equation}
\end{proposition}

\begin{proof}
Split \(J=J_{\rm out}+J_{\rm in}\) by assigning arrows of height
\(\ell>h\) to the first term and the other arrows to the second,
using \eqref{eq:height}. For either test, the following observation
will turn the angular bound into an integral. If a matching has
endpoint mass \(a\le\rho\) and a necessary condition for \(a>f\)
fails on \(F\subset[1/2,\rho]\), then \(F\subset[a,\rho]\), so
\(a\le\rho-|F|\). Here \(|F|\) denotes length.

\smallskip
\noindent\emph{Exterior endpoint.}
Only \(s>h\) is relevant. If \(x=y+sn\) lies over the relative
interior of a facet, its tangent ball gives
\[
      h_C(\omega)\ge \omega\cdot(y-Rn)+R .
\]
Every arrow with \(\ell>h\) therefore satisfies
\begin{equation}\label{eq:outercone}
                       (R+s)n\cdot\omega>R+h .
\end{equation}
The half-angle \(\theta\) of the cone in \eqref{eq:outercone} has
\(\sec\theta-1=(s-h)/(R+h)\). If the endpoint mass of these arrows
exceeds \(f\ge1/2\), \eqref{eq:threshold} and monotonicity of \(\beta\)
give \(s-h\ge\beta(f)(R+h)\ge\beta(f)R\). Thus the endpoint mass
is at most
\begin{equation}\label{eq:outerremain}
          \rho-\int_{1/2}^\rho\one_{\{s-h<\beta(f)R\}}\dd f .
\end{equation}
At all other exterior points use \(\rho\).

Separation by the supporting plane at the nearest point gives
\(p_t(x)\le Q(s/t)\). Multiply the entire nonnegative bound
\eqref{eq:outerremain} by \(Q(s/t)\) before expanding the difference.
For the first term use the exterior density bound. For the second,
the map \((y,s)\mapsto y+sn(y)\) is injective over the relative
interiors of all facets, since \(y\) is the unique nearest point.
Its volume element is \(\dd A(y)\dd s\), as \(n(y)\) is constant on
each facet. Setting \(\eta=s-h\) in the subtracted term gives
\begin{equation}\label{eq:outerJ}
 J_{\rm out}\le \rho\int_h^\infty Q(s/t)e^s\dd s
                 -\int_{1/2}^\rho I_{\rm out}(\beta(f))\dd f .
\end{equation}

\smallskip
\noindent\emph{Interior endpoint.}
In the integral for each ordered pair \(p,q\), change variables to
\(x'=x-Tw\) with \(w=q-p\). Let \(\mathcal A(x')\) consist of the
pairs for which \(x'+Tw\notin C\) and \(\ell\le h\). Thus
\[
  J_{\rm in}=2^{1-d}\int_{\inter C}
        \sum_{(p,q)\in\mathcal A(x')}p_t(x'+Tw)\dd\mu(x').
\]
The pairs in \(\mathcal A(x')\) can originate at different exterior
points. To obtain a matching, use the \emph{same} Gaussian vector
\(G\) for all summands and put \(z=x'+tG\). By linearity of
expectation, for fixed \(x'\) the sum equals the expected number
of pairs in \(\mathcal A(x')\) satisfying
\begin{equation}\label{eq:common}
                            z+Tw\in\inter C .
\end{equation}
Boundaries have Gaussian measure zero. For any pair satisfying
\eqref{eq:common}, we have \(w\cdot(z+Tw)<h_C(w)\), so
\eqref{eq:normal} gives \(w\cdot z<-h_C(w)\). Hence \(z\notin C\)
by symmetry. All surviving pairs, when reversed to \(q\to p\),
belong to the matching at this one point \(z\) by \eqref{eq:arrow}. Thus a bound on
the endpoint mass of the surviving matching, uniform in \(G\) on
\(z\notin C\), enters the integral with multiplier \(1-p_t(x')\).

Write \(x'=y'-un'\) in the interior normal coordinates, with
\(R'=R(y')\) and \(0\le u\le R'\). We also have \(u\le h\) whenever
\(\mathcal A(x')\) is nonempty. Applying the tangent ball bound to
\(h_C(-\omega)\) in \eqref{eq:height} gives
\begin{equation}\label{eq:innercone}
       h\ge\ell\ge R'-(R'-u)n'\cdot(-\omega).
\end{equation}
If \(R'>h\), \eqref{eq:innercone} confines the reversed directions
\(-\omega\) to a cone about \(n'\) with
\(\sec\theta-1=(h-u)/(R'-h)\), as in Figure~\ref{fig:cones}.
By \eqref{eq:threshold}, endpoint mass exceeding \(f\ge1/2\)
requires \(h-u\ge\beta(f)(R'-h)\). If \(R'\le h\), the bound
\(\rho\) suffices. In both cases the surviving mass for
\(z\notin C\) is at most
\[
             \rho-\int_{1/2}^\rho
                \one_{\{h-u<\beta(f)(R'-h)_+\}}\dd f .
\]
When \(R'>h\), the whole interval \(0\le u\le h\) lies in
\([0,R']\). Its excluded part has length
\(\min\{h,\beta(f)(R'-h)\}\). When \(R'\le h\), the indicator
vanishes throughout \(0\le u\le R'\).

\begin{figure}[tbp]
\centering
\newcommand{\conedrawing}[7]{%
\begin{tikzpicture}[scale=1.34,>=Stealth, line cap=round, line join=round,
                    every node/.style={font=\small}]
  \path[use as bounding box] (-1.75,-1.48) rectangle (1.75,2.48);
  \pgfmathsetmacro{\ang}{acos(#2/#1)}
  \draw[ink!52] (-1.63,1)--(1.63,1);
  \fill[ink!4] (0,0) circle[radius=1];
  \draw[ink!70] (0,0) circle[radius=1];
  \fill[accent!14] (0,0)--({90-\ang}:1.54)
                         arc[start angle={90-\ang},end angle={90+\ang},radius=1.54]--cycle;
  \draw[accent,densely dashed] (0,0) circle[radius=#2];
  \draw[ink!80,-{Stealth[length=1.6mm]}] (0,0)--(0,2.14) node[above] {\(#3\)};
  \foreach \sign in {-1,1}{
    \draw[accent,thick] (0,0)--({90+\sign*\ang}:1.65);
    \draw[ink,thin] (0,#1)--({90+\sign*\ang}:#2);
  }
  \draw[accent] (90:.29) arc[start angle=90,end angle={90-\ang},radius=.29];
  \node[accent] at ({90-\ang/2}:.48) {\(\theta\)};
  \fill[ink] (0,0) circle[radius=1.15pt] node[below left] {\(#6\)};
  \fill[ink] (0,1) circle[radius=1.3pt]
    node[above left=1pt,inner sep=1.5pt] {\(#4\)};
  \fill[ink] (0,#1) circle[radius=1.45pt]
    node[above right=1pt,inner sep=1.5pt,#7] {\(#5\)};
\end{tikzpicture}%
}
\begin{minipage}[t]{.46\linewidth}\centering
 \conedrawing{1.78}{1.30}{n}{y}{x}{o}{}\\[-1mm]
 \small Exterior, \(\cos\theta=(R+h)/(R+s)\)
\end{minipage}\hfill
\begin{minipage}[t]{.49\linewidth}\centering
 \conedrawing{.79}{.62}{n'}{y'}{x'}{o'}{xshift=1.5pt,yshift=-1.5pt}\\[-1mm]
 \small Interior, \(\cos\theta=(R'-h)/(R'-u)\)
\end{minipage}
\caption{Sections through the axes of the two cones.
The solid circles are the tangent balls with centers \(o=y-Rn\)
and \(o'=y'-R'n'\). The dashed circles have radii \(R+h\) and
\(R'-h\). Radii to their points of tangency from \(x\) and \(x'\)
bound the possible directions of \(\omega\) and \(-\omega\),
respectively. The interior diagram assumes \(R'>h\).}
\label{fig:cones}
\end{figure}

The nearest supporting plane gives \(1-p_t(x')\ge Q(u/t)\).
Apply this lower bound to the subtracted term and integrate in
interior normal coordinates, setting \(\eta=h-u\) in the excluded
interval. The result is
\begin{equation}\label{eq:innerJ}
 J_{\rm in}\le \rho H(t)
    -\rho\int_{\{x'\in C:\,u>h\}}(1-p_t(x'))\dd\mu(x')
    -\int_{1/2}^\rho I_{\rm in}(\beta(f))\dd f .
\end{equation}
Using \(1-p_t(x')\ge Q(u/t)\) once more and integrating with the
interior distance density in Lemma~\ref{lem:radius}, we get
\[
 \begin{aligned}
 \int_{\{x'\in C:\,u>h\}}(1-p_t(x'))\dd\mu(x')
 &\ge \int_h^\infty Q(u/t)\Prob(R\ge u)\dd u\\
 &\ge \int_h^\infty Q(u/t)(1-u)\dd u .
 \end{aligned}
\]
The bound \(\Prob(R\ge u)\ge1-u\) holds for every \(u\ge0\), including
\(u>1\), where the right side is negative. Adding \eqref{eq:outerJ}
and \eqref{eq:innerJ} and using
\(\rho\mathcal D(t,h)\le\mathcal D(t,h)\) proves \eqref{eq:heat-lower}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:finish}

We take
\[
                   t=\frac1{40},\qquad q=\frac3{10},\qquad h=tq.
\]
Write \(\mathcal I\) for the integral in \eqref{eq:heat-lower}.
By \eqref{eq:heat-upper} and \eqref{eq:heat-lower}, the density
assumption \eqref{eq:assume} implies
\begin{equation}\label{eq:budget}
         \mathcal I\le \mathcal D(t,h)+2\epszero(1+t/5)+t^2/16.
\end{equation}
We will show that the left side is greater than \(0.00135\) and the
right side is less than \(0.00134\).

\subsection{The error in the distance densities}
We use the elementary estimates
\begin{equation}\label{eq:gauss-numbers}
    \phi(0)<0.399,\qquad \phi(q)<0.3815,\qquad Q(q)>0.3819.
\end{equation}
The first follows from \(\pi>3.1415\). For the other two use
\(e^{-x}\le1-x+x^2/2\) for \(x\ge0\) at \(x=q^2/2\) and integrate
the same bound with \(x=z^2/2\) from \(z=0\) to \(z=q\).
Since \(\phi(v)\le\phi(0)<2/5\), we also have
\(Q(z)=1/2-\int_0^z\phi(v)\dd v\ge1/2-2z/5\) for \(z\ge0\).

For a scalar standard Gaussian \(Z_0\), integration of its tail gives
\[
  \int_0^\infty\frac{s^n}{n!}Q(s/t)\dd s
        =t^{n+1}a_n,\qquad a_n=\frac{\E (Z_0)_+^{n+1}}{(n+1)!}.
\]
Thus \(\int_0^\infty 2sQ(s/t)\dd s=t^2/2\).
For \(n\ge2\) we have \(a_n\le0.134\), since \(a_2=\phi(0)/3\),
\(a_3=1/16\), and integration by parts gives \(a_{n+2}=a_n/(n+3)\).
Expand \(e^s-1+s\) in \eqref{eq:penalty}. In the linear term subtract
at least \(\int_0^h 2s(1/2-2s/(5t))\dd s\), and bound each higher
term by its integral starting at zero. This yields
\begin{equation}\label{eq:lossvalue}
 \mathcal D(t,h)\le
 t^2\left(\frac12-q^2\Big(\frac12-\frac{4q}{15}\Big)
               +\frac{0.134t}{1-t}\right)=\frac{90799}{312000000}.
\end{equation}
The two remaining terms on the right of \eqref{eq:budget} sum to
\(3341/3200000\), proving the claimed upper bound.

\subsection{Lower bounds for the two integrals}
Fix \(b>0\). For the exterior term, the function
\(g(r)=\int_0^{br}Q(q+\eta/t)\dd\eta\) is increasing and concave, satisfies
\(g(0)=0\), and has \(g'(\infty)=0\). Thus
\[
             g(r)=\int_0^\infty \min(r,v)(-g''(v))\dd v .
\]
A mean-one exponential variable \(X\) satisfies
\(\E\min(X,v)=1-e^{-v}\). By \eqref{eq:radius}, we may therefore
bound \(\E g(R)\) below by \(\E g(X)\). With
\(\mathcal M(v)=Q(v)/\phi(v)\) this gives
\begin{align}
 I_{\rm out}(b)&\ge\int_0^\infty e^{-\eta/b}Q(q+\eta/t)\dd\eta \notag\\
     &= b\bigl(Q(q)-\phi(q)\mathcal M(q+t/b)\bigr).\label{eq:mills}
\end{align}
For the last equality integrate by parts, then use
\(\phi(q+u)=\phi(q)e^{-qu-u^2/2}\) and the integral representation
\(\mathcal M(v)=\int_0^\infty e^{-vu-u^2/2}\dd u\).

For a rational upper bound on \(\mathcal M(v)\) when \(v>0\), set
\[
 x_{21}=0,\qquad x_i=\frac{i}{v+x_{i+1}}
       \quad (i=20,19,\ldots,1),\qquad
 \mathcal M_{20}(v)=\frac1{v+x_1}.
\]
Indeed, let \(A_i=\int_0^\infty u^i e^{-vu-u^2/2}\dd u\).
Integration by parts gives
\[
     \frac{A_i}{A_{i-1}}=\frac{i}{v+A_{i+1}/A_i}\quad(i\ge1),
      \qquad A_0=\frac1{v+A_1/A_0}.
\]
Replacing \(A_{21}/A_{20}\) by zero gives a lower bound for
\(A_1/A_0\) after twenty order reversals, hence
\(\mathcal M(v)=A_0\le\mathcal M_{20}(v)\).

For the interior term put \(Y_b=\min\{h,b(R-h)_+\}\).
If \(R\le h\), then \(Y_b=0\ge b\min(R,h/b)-bh\). If \(R>h\), then
\[
 Y_b+bh=\min\{h+bh,bR\}\ge\min\{h,bR\}=b\min(R,h/b).
\]
Taking expectations in the common bound and using \eqref{eq:radius}
gives \(\E Y_b\ge b(1-e^{-h/b}-h)\). For \(0\le\eta\le h\), apply
the estimate \(Q(z)\ge1/2-2z/5\) following \eqref{eq:gauss-numbers}
at \(z=q-\eta/t\in[0,q]\). This gives
\(Q(q-\eta/t)\ge0.38+0.4\eta/t\). Integrating up to \(Y_b\)
and applying Jensen's inequality yields
\[
        I_{\rm in}(b)\ge0.38\,\E Y_b+\frac{0.2}{t}(\E Y_b)^2 .
\]

Write \(P_n(r)=\sum_{k=0}^n r^k/k!\), so \(e^{-r}\le1/P_n(r)\)
for \(r\ge0\). Combining the preceding estimates with
\eqref{eq:gauss-numbers} and \eqref{eq:mills}, define
\begin{equation}\label{eq:K}
 \begin{split}
   a(b)&=\bigl[b(1-1/P_{12}(h/b)-h)\bigr]_+,\\
   K_{\rm in}(b)&=0.38\,a(b)+0.2\,a(b)^2/t,\\
   K_{\rm out}(b)&=\bigl[b(0.3819-0.3815\,\mathcal M_{20}(q+t/b))\bigr]_+ .
 \end{split}
\end{equation}
At \(b=0\) set all three quantities to zero. We have proved
\(I_{\rm in}(b)\ge K_{\rm in}(b)\) and
\(I_{\rm out}(b)\ge K_{\rm out}(b)\) for all \(b\ge0\).

\newpage
\subsection{A finite rational comparison}
It remains to evaluate a lower sum for \(\mathcal I\). A rational
minorant for \(C_2(f)\) avoids logarithms in this calculation. For
the Laplace variable \(Z\) of \eqref{eq:L2} and any \(r\ge0\),
\begin{equation}\label{eq:laplace-cap}
 \begin{split}
 C_2(f)&\ge\E\min(Z^2,r^2/2)-(1-f)r^2/2\\
       &=1-(1+r)e^{-r}-(1-f)r^2/2.
 \end{split}
\end{equation}
Indeed, the contribution from outside the central interval is at
most \((1-f)r^2/2\). Since \(V=\sqrt2\,|Z|\) is exponential of
mean one, integration of its tail gives
\[
 \E\min(Z^2,r^2/2)
  =\tfrac12\E\min(V^2,r^2)
  =\int_0^r v\Prob(V>v)\dd v
  =\int_0^r v e^{-v}\dd v=1-(1+r)e^{-r}.
\]

Set \(f_j=j/2000\) for \(1000\le j\le1999\).
For each \(1000\le j\le1998\) put
\[
  c_j=\max_{r\in\{0,0.1,\ldots,8\}}
              \left(1-\frac{1+r}{P_{22}(r)}-(1-f_j)r^2/2\right).
\]
Then \(c_j\le C_2(f_j)\) by \eqref{eq:laplace-cap}. Form \(b_j\)
from \eqref{eq:beta} at \(f_j\), replacing \(L_2(f_j)\) by \(4c_j-f_j\).
We have \(0\le b_j\le\beta(f_j)\). Define the integers
\begin{equation}\label{eq:integer}
 n_j=\left\lfloor 10^8
              \bigl(K_{\rm in}(b_j)+K_{\rm out}(b_j)\bigr)\right\rfloor.
\end{equation}
For \(f\in[f_j,f_{j+1}]\), we have \(\beta(f)\ge\beta(f_j)\ge b_j\).
The integration lengths in \eqref{eq:Iout} and \eqref{eq:Iin} are
nondecreasing in \(b\), and the integrands are nonnegative. Hence
\[
 \begin{aligned}
 I_{\rm out}(\beta(f))+I_{\rm in}(\beta(f))
    &\ge I_{\rm out}(b_j)+I_{\rm in}(b_j)\\
    &\ge K_{\rm out}(b_j)+K_{\rm in}(b_j)\ge 10^{-8}n_j .
 \end{aligned}
\]
Only the pointwise bounds at \(b_j\) are used for \(K_{\rm out}\)
and \(K_{\rm in}\), so their monotonicity is immaterial. All 999
intervals lie in \([1/2,\rho]\) by \eqref{eq:assume}. Integrating
and using the sum in Appendix~\ref{app:finite} gives
\begin{equation}\label{eq:gainvalue}
 \mathcal I\ge\frac{\sum_{j=1000}^{1998}n_j}{2000\cdot10^8}
       =\frac{271339862}{2000\cdot10^8}>0.00135 .
\end{equation}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
By \eqref{eq:lossvalue} the right side of \eqref{eq:budget} is at most
\[
     \frac{90799}{312000000}+\frac{3341}{3200000}<0.00134 ,
\]
contradicting \eqref{eq:gainvalue}. Therefore \(\delta>1/2000\),
which is precisely \eqref{eq:main}.
\end{proof}

\clearpage
\appendix
\section{The integer sum}\label{app:finite}

For each interval of indices \([j_0,j_1]\) the last column gives
the sum of \eqref{eq:integer} on that interval, including both
endpoints. The two preceding columns give the first and last
summands, so the locations of the cuts can be checked separately.
The final block has 99 terms because the left endpoint of the
last rectangle is \(1998/2000\).

\begin{center}
\renewcommand{\arraystretch}{1.13}
\setlength{\tabcolsep}{11pt}
\begin{tabular}{@{}rrrrr@{}}
\toprule
 \(j_0\)&\(j_1\)& \(n_{j_0}\)&\(n_{j_1}\)&\(\sum_{j=j_0}^{j_1}n_j\)\\
\midrule
1000&1099&0&6\,445&219\,422\\
1100&1199&6\,572&28\,921&1\,640\,231\\
1200&1299&29\,223&65\,310&4\,628\,965\\
1300&1399&65\,732&116\,772&8\,936\,769\\
1400&1499&117\,381&180\,302&14\,853\,275\\
1500&1599&180\,950&244\,208&21\,278\,914\\
1600&1699&244\,831&388\,750&29\,489\,178\\
1700&1799&391\,011&578\,337&48\,971\,492\\
1800&1899&579\,930&716\,019&65\,118\,728\\
1900&1998&717\,212&815\,086&76\,202\,888\\
\midrule
\multicolumn{4}{l}{Total}&271\,339\,862\\
\bottomrule
\end{tabular}
\end{center}
\smallskip

Here are details for reproducing the table with rational arithmetic.
For a nonnegative rational \(r\), start with \(s_n=1\) and compute
\[
        s_{k-1}=1+\frac{r}{k}s_k \qquad(k=n,n-1,\ldots,1).
\]
Then \(s_0=P_n(r)\). For \(n=22\) this calculation is needed just
once at each of the 81 grid points. Store the pairs
\((1-(1+r)/s_0,r^2/2)\). For each \(j\), the largest value of
\(x-(1-f_j)y\) over these pairs \((x,y)\) gives \(c_j\).
Compute \(b_j\) as specified above \eqref{eq:integer}. If \(b_j=0\),
take \(n_j=0\). Otherwise use the recurrence for \(n=12\) at
\(r=h/b_j\) and evaluate \(\mathcal M_{20}(q+t/b_j)\) by the
backward recurrence of Section~\ref{sec:finish}. Write the sum
from \eqref{eq:K} as
\[
 K_{\rm in}(b_j)+K_{\rm out}(b_j)=A_j/B_j,\qquad B_j>0,
\]
where \(A_j\) and \(B_j\) are integers. Then \(n_j\) is the quotient
in the Euclidean division of \(10^8 A_j\) by \(B_j\). All operations
before this division are exact.

The difference between the lower bound in \eqref{eq:gainvalue}
and the upper estimate for the right side of \eqref{eq:budget} is
\[
 \frac{135669931}{100000000000}
 -\frac{90799}{312000000}-\frac{3341}{3200000}
       =\frac{84296059}{3900000000000}>0.
\]

\subsection{Python implementation}
The Python 3 listing on the next page uses only the standard library.
The function \texttt{P} implements the recurrence for \(P_n\), and
\texttt{mills} evaluates \(\mathcal M_{20}\). The first ten output
lines give the five columns of the table. The last line gives the
total, the three fractions on the left of the preceding display
and their signed difference.

\clearpage
\noindent\textsc{Exact evaluation of \eqref{eq:integer} and \eqref{eq:gainvalue}}\par
\begin{Verbatim}[fontsize=\footnotesize,baselinestretch=0.88]
from fractions import Fraction as F

def P(r, n):
    s = F(1)
    for k in range(n, 0, -1):
        s = 1 + r*s/k
    return s

def mills(v):
    x = F(0)
    for i in range(20, 0, -1):
        x = i/(v+x)
    return 1/(v+x)

t, q, delta = F(1, 40), F(3, 10), F(1, 2000)
h = t*q
grid = [F(i, 10) for i in range(81)]
lines = [(1-(1+r)/P(r, 22), r*r/2) for r in grid]

def term(j):
    f = F(j, 2000)
    L = max(f-F(1, 2), 6*f/5-F(611, 1000), 7*f/5-F(373, 500))
    z = L**2/(6*(1+f+delta)**2)
    c = max(x-(1-f)*y for x, y in lines)
    v = max(F(0), 4*c-f)/F(2403, 100)
    b = max(2*z/(4+z), v/2+3*v*v/8)
    if b == 0:
        return 0
    a = max(F(0), b*(1-1/P(h/b, 12)-h))
    inner = 19*a/50 + a*a/(5*t)
    outer = max(F(0), b*(3819-3815*mills(q+t/b))/10000)
    return (10**8*(inner+outer)) // 1

total = 0
for first in range(1000, 1999, 100):
    last = min(first+99, 1998)
    block = [term(j) for j in range(first, last+1)]
    print(first, last, block[0], block[-1], sum(block))
    total += sum(block)

gain = F(total, 2000*10**8)
loss = t*t*(F(1, 2)-q*q*(F(1, 2)-4*q/15)+F(134, 1000)*t/(1-t))
upper = 2*delta*(1+t/5) + t*t/16
print(total, gain, loss, upper, gain-loss-upper)
assert total == 271339862 and gain > loss + upper
\end{Verbatim}
\bigskip

\section*{Use of generative AI}
The authors led the research. OpenAI Codex assisted with parts of
the proof, drafted the English manuscript, and wrote the Python
program in Appendix~\ref{app:finite}. The program checks only the
finite rational calculation in Section~\ref{sec:finish}.
The authors take full responsibility for this paper.

\par\noindent\textit{Lean 4 source.} \href{https://github.com/alizeisnotalice/PTZ-Lean/tree/230180f9b139ce650644f017cf9104a943d90713/Papers/a-uniform-upper-bound-for-acute-sets}{Paper-specific Lean 4 repository (fixed commit).}\par

\end{document}